\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,fancyhdr,enumitem}
\usepackage[bookmarksnumbered,unicode,pdfencoding=auto,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{172D40}
\definecolor{teal}{HTML}{005C59}
\definecolor{slate}{HTML}{45596B}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdftitle={Independent Ceresa classes on a fixed elliptic cube},
 pdfauthor={Christopher D. Long},
 pdfkeywords={Ceresa cycles, Griffiths groups, elliptic curves, Abel-Jacobi maps, isogenies}}

\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\casehead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Qd}{\Q_2}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\HH}{\mathcal H}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Griff}{Griff}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\spn}{span}
\newcommand{\p}{\mathfrak p}
\newcommand{\q}{\mathfrak q}
\newcommand{\aP}{\mathfrak P}
\newcommand{\aQ}{\mathfrak Q}
\newcommand{\Zt}{\mathbb Z_2}
\newcommand{\etH}{H_{\et}}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\Tw}{D_u}
\title{Independent Ceresa classes\\on a fixed elliptic cube}
\author{Christopher D. Long}
\date{December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
Let \(E\) be an elliptic curve over a number field. If its \(j\)-invariant
has a pole at a finite place of odd residue characteristic, the rational
Griffiths group of codimension-two cycles on its geometric cube is
infinite dimensional. We construct cycles whose \(2\)-adic Abel--Jacobi
images in the symmetric cube are linearly independent as their fields
of definition vary. Their Galois spans have pairwise disjoint sets
of irreducible constituents. Starting from the quartics of Shnidman
and Sweeting, we prescribe a collision of marked points at the pole
and arrange a ramified quadratic twist at a second place. The proof
uses the integral Ceresa class of a tetrahedral degeneration and a
valuation calculation for marked isogenies of prime degree.
\end{abstract}

\section{Statement and strategy}
Fix a number field \(F\), an algebraic closure \(k\), and an elliptic curve
\(E/F\). Write \(G_K=\Gal(k/K)\) for \(F\subseteq K\subseteq k\). Set
\[
 V_E=\Sym^3\etH^1(E_k,\Qd)(2),\qquad
 \HH_E=\varinjlim_{[K:F]<\infty} H^1(G_K,V_E).
\]
Here cohomology is continuous and the transition maps are restrictions.
Write \(\Phi_E\) for the \(2\)-adic Abel--Jacobi map on homologically
trivial codimension-two cycles on \(E_k^3\) with rational coefficients,
projected to \(\HH_E\) by K\"unneth decomposition and symmetrization.
We take \(\Griff^2=\CH^2_{\rm hom}/\CH^2_{\rm alg}\).

\begin{thm}\label{main}
Assume \(v_{\q}(j(E))<0\) for a finite place \(\q\) of odd residue
characteristic. The map \(\Phi_E\) factors through \(\Griff^2(E_k^3)\otimes\Q\).
For every finite set \(S\) of finite places there are homologically trivial
cycles \(z_i\) on \(E_k^3\), \(i\ge1\), with \(\xi_i=\Phi_E(z_i)\ne0\)
and the following properties.
\begin{enumerate}
\item At places \(\p_i\notin S\) of good reduction over pairwise distinct
rational primes there are inertia elements \(\sigma_i\) acting by
\(-1\) on \(\xi_i\) and trivially on all earlier \(G_F\)-orbits.
\item The finite-dimensional \(G_F\)-modules
\(W_i=\spn_{\Qd}(G_F\xi_i)\) have pairwise disjoint sets of irreducible
constituents. The \(\xi_i\) are linearly independent over \(\Qd\),
even modulo \(\HH_E^{G_{F_S}}\), where \(F_S\) is the maximal extension
in \(k\) unramified outside \(S\) at finite places.
\end{enumerate}
In particular \(\dim_{\Q}\bigl(\Griff^2(E^3_k)\otimes\Q\bigr)=\infty\).
\end{thm}

The pole order may be even. The fields defining the cycles vary.
The theorem leaves open the case of \(j\) integral away from \(2\).

\newpage
\casehead{The projection}
Restriction is injective by corestriction over \(\Qd\).
Conjugation gives a \(G_F\)-action, with the image from \(K\)
fixed by \(G_K\). All cycles and equivalences descend to finite
extensions. We project to the \(H^1\otimes H^1\otimes H^1\) summand
and symmetrize the vector spaces. The geometric permutation projector
uses alternating signs because the degrees are odd.

A pole excludes complex multiplication, by integrality of singular
moduli \cite[Chap.~II]{Tate}. For non-CM \(E\), Serre's theorem \cite{Serre}, in the form of \cite[Thm.~1.1]{Zywina}, gives open
dyadic image over each finite extension. Thus \(V_E\) is irreducible
there, since the symmetric cube is irreducible for \(\GL_2\) in
characteristic zero. An algebraically trivial cycle is a sum of
images of degree-zero divisors on smooth projective curves \(D\)
under correspondences, by the curve definition of algebraic equivalence
and closure over a compactification. The induced maps
\(\etH^1(D_k,\Qd)(-1)\to V_E(-2)\) are zero. Indeed a nonzero one would
be surjective over a field of definition. Comparison with Betti cohomology
would make the corresponding rational Hodge map surjective. The source
has types \((2,1),(1,2)\), whereas the target before twisting by \(2\)
also has type \((3,0)\). Functoriality of Abel--Jacobi proves the
factorization. Here and below we use the localization construction of
Abel--Jacobi as in \cite[\S4]{HM}, equivalently the first edge class
of its continuous cycle class \cite[\S6, especially (6.14) and (6.15)(c)]{Jannsen}.
For the curve correspondence, pull back to the product, cup with
the correspondence class and push forward. On the first edge term
this acts by the geometric correspondence on coefficients, since
the divisor class is already in filtration one.

\casehead{Prior work}
The Ceresa cycle measures the difference between an Abel curve in
its Jacobian and its image under inversion \cite{Ceresa}.
We vary the curve while keeping the abelian threefold on which
we compare the resulting cycles fixed.
Shnidman and Sweeting used the quartics of Section~\ref{quart} in their study
of modified diagonals \cite[\S5]{SS1}. Their isogeny and quadratic
character argument for infinite rank appears in
\cite[\S13]{SS2}. For the rational Legendre parameter \(t\) of
\cite[Thm.~13.2]{SS2}, the stated hypotheses include an odd prime \(q\) with
\(v_q(t)>0\), dyadic image \(I+2M_2(\Zt)\), and a
prime \(p\equiv\pm5\bmod 12\) with \(v_p(t-1)>0\).
Theorem~\ref{main} works over arbitrary number fields with no prescribed
level structure or maximal image hypothesis. It also separates the
irreducible constituents of the resulting Galois spans.
We use the family and the separation strategy of \cite{SS1,SS2}
but prove the needed local assertions below.

For comparison, the Fermat cubic \(E_0\) has complex multiplication.
Schoen \cite{Schoen} and Scavia \cite[arXiv version, Thms.~1.1--1.2 and the discussion
following Thm.~1.2]{Scavia} give infinite
\(\Griff^2(E_0^3)/\ell\) over \(\overline{\Q}\) for \(\ell>5\).
Finiteness of \(\Griff^2[\ell]\) by Merkurjev--Suslin
\cite{MS}, as recalled in \cite[arXiv version, p.~2]{Schreieder}, then implies
infinite rational rank. Indeed, for an abelian group \(G\) of finite rank
\(r\) with \(\dim_{\F_\ell}G[\ell]=s<\infty\), every finitely generated
subgroup has quotient modulo \(\ell\) of dimension at most \(r+s\).
This bounds the size of every finite independent family in \(G/\ell\)
by lifting its elements to \(G\).

\casehead{Two places}
The local test of \cite[Prop.~5.5]{SS1} concerns a sum of modified
diagonals. We work directly with the primitive Ceresa class.
At the pole, two marked points must collide in a prescribed way.
This yields an inertia class of order \(16\) by the calculation
of Corey, Ellenberg and Li \cite[Example~7.2 and Remark~7.5]{CEL}
and the integral comparison in Section~\ref{pole}.
At a variable prime of good reduction a ramified twist forces the
kernel of rationalization to have exponent at most two. The central
arithmetic step is to impose both conditions on an isogenous curve.
Charles's theorem \cite{Charles} supplies the variable primes. The
marked quotient in Section~\ref{isosec} gives valuation one in the
field of the subgroup in both reduction types.

\newpage
\section{The quartic and the primitive lattice}\label{quart}
Let \(u\ne0,1,4\) in a characteristic-zero field, put \(d=4-u\), and set
\[
\begin{aligned}
 E_u&:\ y^2=x(x-1)(x-1+u), & \Tw&:\ d y^2=x(x-1)(x-1+u),\\
 C_u&:\ x^4+y^4+z^4+(u-2)(x^2y^2+y^2z^2+z^2x^2)=0 .
\end{aligned}
\]
The last equation defines a smooth plane quartic of genus three.
After dividing the partial derivatives by twice each nonzero coordinate,
the relevant principal minors of the matrix on squared coordinates are
\(2,u(4-u),2(u-1)(4-u)^2\). This also works over any field of
odd characteristic with the indicated factors invertible.
Write \(J_u=\Jac(C_u)\).

\begin{lem}\label{isog}
There is an isogeny \(J_u\to\Tw^3\) over the parameter field.
The three elliptic factors on \(H^1\) afford the three distinct nontrivial
characters of the group of coordinate sign changes modulo common sign.
\end{lem}
\begin{proof}
The split Jacobian construction is due to Howe, Lepr\'evost and
Poonen \cite[Prop.~15]{HLP}. See \cite[Lemmas~5.1--5.2]{SS1}
for this family. We check the twist and the three characters explicitly.
In the chart \(z=1\) put \(r=y\), \(w=2x^2+(u-2)(r^2+1)\).
Then
\[
 w^2=a(r^4+1)+br^2,\qquad a=u(u-4),\qquad b=2(u-2)(u-4).
\]
The functions \(X=ar^2,\ Y=arw\) satisfy
\(Y^2=X(X^2+bX+a^2)\). Quotienting this cubic by \((0,0)\)
gives \(Y_1^2=X_1(X_1^2-2bX_1+b^2-4a^2)\), via
\(X_1=X+b+a^2/X,\ Y_1=Y(1-a^2/X^2)\).
The other roots are \(b+2a=4d(1-u)\) and \(b-2a=4d\).
Set \(X_1=4d x_1,\ Y_1=8d^2 y_1\) to obtain \(\Tw\).
The maps extend over smooth projective models.
The differential pulls back to a nonzero constant times \(dr/w\).
It is fixed by the \(x\)-sign and negated by the \(y\)-sign.
Cyclic permutations give three independent differentials. The induced
homomorphisms on Jacobians therefore give the isogeny. No base point or
square root of \(d\) is required.
\end{proof}

For a smooth projective genus-three curve \(C/K\) with Jacobian \(J\), put
\[
 H=\etH^1(C_{\bar K},\Zt(1))=T_2J,\qquad
 L=(\textstyle\bigwedge^3 H)(-1),\qquad M=L/(\omega\wedge H).
\]
Here \(\omega\in(\bigwedge^2 H)(-1)\) is the polarization tensor,
with sign immaterial. The Abel map and exterior cup product identify
\(L\) with \(\etH^3(J_{\bar K},\Zt(2))\). For the Abel--Jacobi class we use the
Poincaré duality convention of \cite[\S4.2]{HM}. The two identifications
agree up to sign on the primitive quotient. Indeed in a symplectic
basis their ratio on the exterior cube is
\(\pm(1-\omega\wedge c)\), with \(c\) symplectic contraction normalized
by \(c(a_i b_i h_j)=h_j\) for \(j\ne i\), writing products for wedges.
This follows on triples from three distinct handles and on those
of the form \(a_i b_i h_j\) using volume \(\omega^3/3!\).
In a symplectic basis \(a_i,b_i\), \(\omega=\sum_i a_i\wedge b_i\)
after trivializing the twist. For each basis vector \(h\) of handle
\(i\), the coefficient on \(h\wedge a_j\wedge b_j\), \(j\ne i\),
recovers its coefficient in the input to \(\omega\wedge-\), up to sign.
Thus \(M\) is free. The integral quotient matters at \(2\), where
contraction composed with this inclusion is multiplication by \(\pm2\).

For \(P\in C(K)\), write \(C_P\) for its Abel image and put
\(Z_P=[C_P]-[-1]_*[C_P]\). Inversion acts trivially in degree four,
so this cycle is homologically trivial. Its Abel--Jacobi image in
\(H^1(G_K,M)\) is the primitive Ceresa class \(\nu(C)\), independent
of \(P\) and functorial under isomorphisms by \cite[Prop.~4.7 and \S10.4]{HM}.
We use the integral class of this difference, with no division by two.

\begin{lem}\label{invariants}
For \(C=C_u\), with \(E_u\) non-CM, the map
\(L_{\Qd}^{S_4}\to M_{\Qd}^{S_4}\) is an isomorphism.
Under pullback by the dual isogeny \(\Tw^3\to J_u\) each side
identifies with \(\Sym^3\etH^1((\Tw)_{\bar K},\Qd)(2)\).
If \(\nu(C)_{\Qd}\ne0\), the pullback of \(Z_P\) has nonzero
Abel--Jacobi image projected to that summand.
\end{lem}
\begin{proof}
The group \(S_4\) here is the group of signed coordinate permutations
modulo common sign, defined over \(K\). Its normal Klein group acts as
in Lemma~\ref{isog}. On rational \(H^1\) the action is on the multiplicity
space of three copies of elliptic \(H^1\), since \(\End^0((\Tw)_{\bar K})=\Q\).
The three character lines are permuted transitively. A transposition fixing
one such line acts by \(-1\) there. For the line in the preceding proof
the transposition interchanges \(y,z\), taking
\(r\mapsto 1/r,\ w\mapsto w/r^2\). On the exchanged pair the determinant
is \(-1\) since the operator is an involution. Thus the determinant on
the multiplicity space is trivial on all generators, including sign changes.
The same statements hold after duality.

Klein invariance in the exterior cube requires one vector from each
of the three character spaces. Permutations act there by the ordinary
permutation of the elliptic tensor factors multiplied by the determinant
just computed. This gives the indicated symmetric cube.
There are no invariants in \(H_{\Qd}\). Rational averaging therefore
identifies the two invariant subspaces, and commutes with Galois
cohomology as the projectors split. The primitive class is invariant by
functoriality. Its nonzero image must therefore come from the invariant
part of the Abel--Jacobi class in \(L_{\Qd}\). Projection to the
\((1,1,1)\) Künneth component followed by ordinary symmetrization
selects exactly this part.
\end{proof}

\section{An integral calculation at the pole}\label{pole}
\begin{prop}\label{lower}
Let \(B\) be a finite extension of \(\Q_\ell\), \(\ell\) odd, containing a
primitive cube root \(\zeta\). Suppose \(v_B(u)>0\), \(u\ne0\).
The restriction of \(\nu(C_u)\) to inertia has order \(16\)
in \(H^1(I_B,M)\). Only the lower bound is needed for Theorem~\ref{main}.
\end{prop}
\begin{proof}
We compare the two specializations of a single integral extension.
All choices of geometric paths in this argument change identifications
by isomorphism.

\casehead{A common base}
Let \(R\) be the valuation ring in the completion of the maximal
unramified extension of \(B\). It is a complete discrete valuation ring
with algebraically closed residue field. Put
\(U=\operatorname{Spec}(R[[t]][1/t])\).
The curves \(C_t\) and Jacobians \(f:J\to U\) are smooth there, since
\(t-1,t-4\) are units. The point \(P=[\zeta:\zeta^2:1]\)
is a section, including over residue characteristic three.
For \(\Lambda=\Z/2^n\) we construct the Abel--Jacobi extension on \(U\).

Let \(Z\) be the union of the two relative Abel curves \(C_P\) and
\([-1]C_P\). They meet set-theoretically in the zero section. Indeed
\(Q+Q'\sim 2P\) implies \(Q=Q'=P\) by nonhyperellipticity of a
smooth plane quartic in every geometric fiber. Cohomology with supports only uses the underlying closed sets,
so the scheme structure of the intersection is immaterial.
Each curve has relative
codimension two, the zero section codimension three. Relative purity
for smooth pairs \cite[Exp.~XVI, 3.7--3.8.1]{SGA} and Mayer--Vietoris for
supports give, compatibly with base change,
\[
 R^j_Z f_*\Lambda(2)=0\quad(j<4),\qquad R^4_Z f_*\Lambda(2)=\Lambda^2.
\]
Here \(R^j_Z f_*\) denotes the cohomology sheaves of direct image with
supports. In the localization sequence for \(f^\circ:J-Z\to U\), pull
back \(R^3 f^\circ_*\Lambda(2)\to\Lambda^2\) along \(1\mapsto(1,-1)\).
The two Gysin classes agree in \(R^4f_*\Lambda(2)\) by inversion.
One gets an extension of \(\Lambda\) by \(R^3 f_*\Lambda(2)\).
It is locally constant, since the quotient has an étale local lift of
\(1\). The comparison with a base-changed extension is an isomorphism
on both ends by smooth proper base change and the supports calculation,
hence also in the middle. This is the localization definition
\cite[\S4.1, (9)]{HM} on field fibers. Push out by the primitive
quotient. The resulting extensions by \(M/2^nM\) are compatible in \(n\).

\casehead{A single procyclic group}
Write \(\Pi=\pi_1(U)\). The maximal pro-\(2\) quotient of \(\Pi\)
is \(\Zt(1)\) with coordinate given by compatible roots of \(t\).
Indeed \(R[[t]]\) is a regular local ring, hence factorial. The
localization has trivial Picard group, with units a power of \(t\)
times a unit of \(R[[t]]\). The latter units are squares by Hensel's
lemma. Kummer theory gives \(H^1(U,\F_2)=\F_2\cdot[t]\),
where the right side denotes the one-dimensional span of the class
of \(t\). Every finite \(2\)-group quotient is cyclic by the Frattini
criterion, and the Kummer covers have unbounded degree by the
\(t\)-valuation. All \(2\)-power roots of unity are in \(R\).

The action on \(H\) has pro-\(2\) image. At the generic point use
Lemma~\ref{isog} on the rational module. The twist has rational
two-torsion and its integral image lies in \(1+2M_2(\Zt)\), a
pro-\(2\) group. A rational conjugation preserves this property of
the image, and the original integral action embeds in the rational
one. The generic Galois group surjects onto \(\Pi\) by normality.
The claim follows for \(M\) too. Each extension representation, on
choosing a module splitting, has finite \(2\)-group image because
its translation group is a \(2\)-group. Thus both the coefficients
and the cocycle factor through this same Kummer quotient.

\casehead{The complex transversal}
Choose a field embedding \(\operatorname{Frac}(R)\hookrightarrow\C\)
using characteristic zero and cardinality at most the continuum.
Coefficientwise inclusion yields a map \(\operatorname{Spec}\C((t))\to U\)
whose Galois group surjects onto the Kummer quotient.
The family here comes from the algebraic \(t\)-line with \(0,1,4\)
deleted. At \(0\) its quartic factors as
\[
 (x+y+z)(x+y-z)(x-y+z)(x-y-z).
\]
These are four lines in general position. At each of their six nodes,
represented by permutations of \([1:\pm1:0]\), the derivative with
respect to \(t\) is \(1\) in those coordinates. All six thicknesses
are one. The local monodromy is a product of the six commuting
Dehn twists, up to simultaneous inversion \cite[Prop.~3.1]{CEL}.
It is unipotent on \(H\) and on \(M\).

For precision about the integral comparison, on the algebraic complex
family the étale extension is the completion of the topological
Abel--Jacobi class by \cite[Props.~4.6, 6.4 and \S10]{HM}.
After projection the universal topological class restricts on the
Torelli group to twice
the Johnson homomorphism. This determines the class by
\cite[Prop.~10.3(ii)--(iii)]{HM} and agrees with the cocycle
in \cite[\S\S2.2 and 3.2]{CEL}. Indeed for the hyperelliptic
involution \(\tau\) the commutator formula on Torelli gives
\(J(f)-\tau J(f)=2J(f)\). The unpointed identification follows
also from \cite[Thm.~10.5]{HM}. The map from \(\C((t))\)
corresponds to the profinite small loop at zero. This can be checked
on each finite cover by normalization, where a branch is given
analytically and formally by \(t=s^e\) after absorbing a unit.
Choose the generator of the pro-\(2\) quotient accordingly and call
its linear action \(T\). Inverting the loop does not change the order.

\casehead{A certificate in the primitive quotient}
Use the symplectic basis of \cite[Example 7.2, (7.2)--(7.3)]{CEL}.
Write juxtaposition for exterior multiplication. The unit \(K_4\)
multitwist fixes \(b_i\) and takes \(a_i\) to \(a_i+Qa_i\), where
\(Qa_i=\sum_j(4\delta_{ij}-1)b_j\). A simultaneous opposite twist
convention replaces the derivation below by its negative.
Filter by at least \(j\) letters \(b\). The polarization relations
are homogeneous in this count. The representative in the cited
calculation has at least two such letters and its grade-two part is
\[
 v=a_1 b_1 b_2-a_2 b_1 b_2+a_2 b_1 b_3-a_2 b_2 b_3 .
\]
Terms with three \(b\)'s do not affect the following test.
If \(m\) kills the coinvariant class, write the multiple of the
representative as \((T-1)y\) in \(M\). Then \(y\) has zero grade
zero. Indeed \((T-1)(a_1a_2a_3)\) has coefficient \(\pm3\) on
\(a_1a_2b_3\) in grade one, untouched by \(\omega\wedge H\).
Consequently \(mv\) belongs, modulo \(\omega\wedge\langle b_i\rangle\),
to the image of
\[
 D(a_i a_j b_k)=a_i (Qa_j)b_k-a_j (Qa_i)b_k .
\]
\newpage
Order the columns by the pair \(ij=12,13,23\), then \(k=1,2,3\),
and the rows \(a_i b_j b_k\) first by \(i\), then \(jk=12,13,23\).
The integer row \(w=(3,5,7,3,-7,-5,-9,-3,3)\) satisfies
\[
 wD=32e_3^{\,t},\qquad w(\omega b_i)=0,\qquad wv=-2 .
\]
Hence \(16\mid m\). Conversely the integral column
\(s=(-9,7,-1,-3,1,1,-1,3,-1)^t\) satisfies \(Ds=16v\).
Lifting \(s\) and subtracting its image by \(T-1\) leaves only a
three-\(b\) term. This is zero in coinvariants because
\((T-1)(a_1 b_1 b_2)=-b_1 b_2 b_3\). Thus the order is exactly
\(16\), recovering \cite[Remark 7.5]{CEL} from (7.2)--(7.3).

\casehead{Specialization without loss of order}
Identify the Kummer quotient with \(\Zt\) as above.
Continuous \(H^1(\Zt,M)\) is \(M/(T-1)M\) by evaluation on its
generator. One can first use the finite quotients \(M/2^nM\)
and pass to the limit, since the invariants at each level are finite
and \((T-1)M\) is compact. The field point \(t=u\) in
\(\operatorname{Frac}(R)\) induces image \(r\Zt\) with
\(r=v_B(u)>0\) normalized integrally. Indeed every unit admits
compatible \(2\)-power roots there, while adjoining the corresponding
roots of a uniformizer gives the full tower by Eisenstein.
The restriction map on coinvariants is
\[
 M/(T-1)M\longrightarrow M/(T^r-1)M,\qquad
 [x]\longmapsto[N_rx],\qquad N_r=\sum_{i=0}^{r-1}T^i .
\]
Unipotence gives \(\det N_r=r^{\operatorname{rank} M}\ne0\).
Since \(M\) is free and \(T^r-1=N_r(T-1)\), the map is injective,
including for even \(r\). This argument is on the integral inverse
limit. Inflation along a surjection of groups is injective in degree one.
Finally the absolute Galois group of \(\operatorname{Frac}(R)\) maps
onto \(I_B=G_{B^{\rm nr}}\). Indeed the henselian field
\(B^{\rm nr}\) is relatively algebraically closed in its completion.
If an algebraic element lies there, approximate it by an element of
\(B^{\rm nr}\) closer than all distinct conjugates and apply
Krasner's lemma. Thus the compact image fixes only \(B^{\rm nr}\)
inside its separable closure, proving surjectivity. Inflation now
gives the exact assertion on \(I_B\). The lower bound alone already
follows by functoriality of restriction.
\end{proof}

\section{Controlling a marked quotient at the variable prime}\label{isosec}
Write
\[
 A=E_4:\ y^2=x(x-1)(x+3),\qquad j(A)=35152/9.
\]
Only the elliptic curve is used at \(u=4\). By \cite[Thm.~1.1]{Charles},
there are infinitely many finite places \(\p\) of \(F\) where
\(E\) and \(A\) have geometrically isogenous reductions. Discard
any finite set requested, places over \(2,3\), bad reduction, primes
ramified in \(F/\Q\), and those where \(j(A)\) reduces to \(0,1728\).
Choose one remaining \(\p\), write \(p\) for its residue characteristic
and fix a prolongation to \(k\). We will construct a finite \(K/F\)
and an isogeny \(E_K\to E_u\) over \(K\) satisfying
\begin{equation}\label{values}
 v_{\aQ}(u)>0,\qquad v_{\aP}(4-u)=1,\qquad
 E_u\text{ has good reduction at }\aP ,
\end{equation}
where \(\aQ\mid\q,\ \aP\mid\p\) and valuations have value group \(\Z\).

\subsection{Prescribing one of the three points of order two}
Write \(E_0,A_0\) for the geometric reductions at \(\p\). There is
a prime-to-\(p\) isogeny \(\phi_0:E_0\to A_0\).
Start in the reverse direction. Inseparable factors can be stripped
off by relative Frobenius, since \(A_0\) is defined over \(\F_p\).
A separable kernel of order divisible by \(p\) contains a geometric
subgroup of order \(p\), so the curve is ordinary and this subgroup
is unique. It is the kernel of Verschiebung on \(A_0\), again an
endomorphism under the same identification. Strip these factors
until the degree is prime to \(p\), then dualize. We use the Frobenius factorization, dual isogeny
and formal group conventions of \cite[Chaps.~III--V]{AEC}.

At a prolongation of \(\q\), the Tate uniformization after passing
to split multiplicative reduction singles out a rational line
\(\ell\subset V_2E=T_2E\otimes\Qd\). It is the line of roots of
unity. On a sufficiently small open inertia group the matrices are
unipotent upper triangular with infinitely many upper entries,
because the Tate parameter has positive valuation and the
\(2\)-power roots of unity are unramified. This follows from the
Tate parametrization \cite[Chap.~V]{Tate} by taking the successive
\(2\)-power roots of the parameter. The common fixed line survives
any finite extension and is transported by isogenies. To reduce such
a line modulo \(2\), we always intersect it with the integral Tate
module of the \emph{target} first.

With our identification at \(\p\) fixed by good reduction, changing
the prolongation of \(\q\) gives infinitely many lines \(\ell\),
since the Galois image is open. The \(p\)-Frobenius \(\pi\) on
\(A_0\) has at most two eigenlines, since its integer trace cannot
have square \(4p\). Choose the prolongation of \(\q\) so that
\(v,\pi v\) form a basis of \(V_2 A_0\), where \(v\) is primitive
on \(\phi_0(\ell)\). Let \(w\) be a primitive vector reducing to
the point \((0,0)\) on \(A_0\). Write \(w=a v+b\pi v\).
Clear denominators by \(2^m\), \(m\ge0\), and use the Chinese
remainder theorem to find integers \(c,h\) with
\[
 c v+h\pi v\equiv 2^m w\pmod {2^{m+1}T_2 A_0},\qquad
 c\equiv1,\ h\equiv0\pmod p .
\]
The endomorphism \([c]+[h]\pi\) has degree
\(c^2+\operatorname{tr}(\pi)ch+ph^2\) prime to \(p\).
For \(\phi=([c]+[h]\pi)\phi_0\) the saturated line reduces
to the desired point, even if \(\deg\phi\) is even.

Lift \(\ker\phi\) by the specialization bijection on torsion of
its order. Its global field of definition is unramified at the
chosen place because inertia acts trivially on all this torsion.
Quotienting gives \(E\to E'\) with good reduction, whose special
fiber is identified with \(\phi\) by the quotient property.
Order the three nonzero points of \(E'[2]\) according to
\(0,1,-3\) on \(A_0\). This costs only an unramified extension at
\(\p\). If necessary, residue field identifications can be made
after a further finite unramified extension locally. The first
label on \(E'\) is the reduction modulo two of its toric line at
the chosen prolongation of \(\q\).

\subsection{A local valuation lemma}
Work now over a finite unramified \(B/\Q_p\), enlarging it
unramifiedly to fix the marked reduction if needed. For any
geometric subgroup \(C\subset E'[p]\) of order \(p\), write
\(B(C)\) for the field of the subgroup. Transport the marking by
the quotient \(f:E'\to B_C=E'/C\). The affine coordinate on
\(B_C/\{\pm1\}\) sending the origin to infinity and the first
two labels to \(0,1\) gives the third label \(\lambda_C\).
Write \(v(p)=1\).

\begin{lem}\label{contact}
Some \(C\) satisfies
\[
 v(\lambda_C+3)=1/e,\qquad e=e(B(C)/B)=[B(C):B].
\]
In the ordinary case \(e\) is \(p-1\) or \(p\). In the
supersingular case every \(C\) works with \(e=p+1\).
\end{lem}
\begin{proof}
Over the subgroup field the schematic closure in \(E'[p]\)
is finite flat, since its finite coordinate ring is torsion free
over the valuation ring. Its square is also flat, so the group
laws extend by schematic density. Formation of the closure commutes
with flat extensions of valuation rings by the same torsion-free
criterion. The quotient is an elliptic scheme
\cite[Prop.~1.5]{Conrad}. On the special fiber the map of degree
\(p\) is either purely inseparable or separable. In the former case
it is Frobenius up to target isomorphism, in the latter Verschiebung
by uniqueness of the étale kernel. Both preserve the labels since
\(A_0[2]\) is rational over \(\F_p\) and their composite is \([p]\).
Thus \(\lambda_C\equiv-3\). In a good Weierstrass equation the
root differences are units. Passing to a Legendre equation with the
prescribed marking needs at most the square root of a unit, hence
only an unramified extension. The parameter itself is in \(B(C)\)
because the ordered points are rational there and the coordinate
is determined on the quotient line by the three rational labels
\(\infty,0,1\).

\enlargethispage{1.6\baselineskip}
\casehead{Ordinary case}
Over a finite splitting extension all \(p\)-torsion points are
defined. Reduction onto the \(p\) geometric points of the special
fiber is surjective. After splitting the residue points one may
lift the idempotents of the finite flat algebra over the henselian
base, and every nonzero factor has nonempty generic fiber.
The formal kernel is a single Galois-stable line \(C_0\).
Each other line has étale closure, as its sections have distinct
reductions. Pick two such lines \(C_1,C_2\), with generators
\(P_1,P_2\) reducing to the same nonzero point.
Their difference is a nonzero formal \(p\)-torsion point.
In a parameter \(T\) over \(\OO_B\) it has valuation \(1/(p-1)\).
Indeed \([p](T)\) has linear term \(pT\), coefficients in degrees
\(2,\ldots,p-1\) divisible by \(p\) by reduction of the invariant
differential, and a unit in degree \(p\) by height one. For a
nonzero root of positive valuation the two extreme terms must tie.

Suppose both \(v(\lambda_{C_i}+3)>1/(p-1)\).
Over a common splitting valuation ring \(\OO\), enlarged
unramifiedly as necessary, put \(I=\{x:v(x)>1/(p-1)\}\).
Over \(\OO/I\) the two marked Legendre targets are identified.
After adjusting one sign, the reductions of the two quotient maps
agree over the residue field. Indeed their special kernels agree,
and a pointed automorphism fixing the labels is \(\pm1\), since
it fixes \(0,1,\infty\) on the quotient line.
The maps then agree over \(\OO/I\). Their difference has topological
image in the zero section and factors through an affine neighborhood
of it, so is constant by \(H^0(E'_{\OO/I},\mathcal O)=\OO/I\).
Here the base is local Artinian, so its
special fiber has the same underlying topological space, and a proper
smooth elliptic curve has only base functions. The constant is zero
because both maps preserve the origin. The two kernels thus agree modulo \(I\),
where étaleness gives a unique lift of the chosen special point.
This forces \(P_1=P_2\) modulo \(I\). The formal parameter of \(P_1-P_2\)
would then lie in \(I\), contradicting its exact valuation.

For at least one line \(0<v(\lambda_C+3)\le1/(p-1)\).
Its orbit has size at most \(p\), since the formal line is fixed.
Writing \(v(\lambda_C+3)=n/e\) in the subgroup field gives
\(1\le n\le e/(p-1)\le p/(p-1)<2\). Hence \(n=1\) and
\(p-1\le e\le[B(C):B]\le p\). As \(e\) divides the degree,
equality of degree and ramification index follows.

\casehead{Supersingular case}
For any \(C\), use the integer valuation \(v_L\) on \(L=B(C)\)
and its unramified enlargements. Put \(e=v_L(p)\le [L:B]\le p+1\).
In formal parameters write \(f=\sum f_i T^i\) for the quotient
and \(g=\sum g_i T^i\) for its dual.
The latter extends over the valuation ring because \([p]\) kills
the closure and factors through the quotient. Both compositions
are \([p]\) by agreement on the generic fiber. Use the original unramified
parameter on \(E'\) and the Legendre parameter \(-x/y\) on \(B_C\).
Both reductions are purely inseparable of degree \(p\), so \(f_p,g_p\)
are units, \(a=v_L(f_1)>0,\ b=v_L(g_1)>0\), and \(a+b=e\).
For \(1\le i<p\), \(f_i\in f_1\OO_L\) and \(g_i\in g_1\OO_L\),
allowing the unramified enlargement in this notation. Indeed
pullback of normalized invariant differentials gives
\(U(f) f'=f_1 V\) for unit series \(U,V\), and \(i\) is invertible.

The coefficient of \(T^p\) in \(g\circ f=[p]_{E'}\) has
valuation at least \(e\) by height two and the unramified base.
The contributions with outer degrees \(1,p\) have valuations
\(b,pa\). For \(2\le i<p\) the valuation is at least
\(b+ia>e\), since all inner degrees used are \(<p\).
As \(b<e\), cancellation forces \(b=pa\). Since \(a,b\) are positive integers
and \(e=(p+1)a\le p+1\), we obtain \(e=p+1\),
\(a=1,\ b=p\), and the subgroup field is totally ramified.
Reversing the composition gives
\[
 v_L\big([T^p]\,[p]_{B_C}(T)\big)=1
\]
from the unique term \(f_1 g_p\) of smallest valuation.
If \(v_L(\lambda_C+3)\ge2\), the Legendre equation and chosen
parameter would agree modulo the square of the maximal ideal with
those of \(A\). Its corresponding coefficient is divisible by \(p\)
by supersingularity. This is impossible and proves the assertion.
\end{proof}

\subsection{Returning to the number field}
Realize any finite unramified enlargement used to fix the marked
special fiber by a number field extension at the chosen place.
For example, lift, over the current number field, a monic separable irreducible polynomial for
the residue field extension and take one root. Apply
Lemma~\ref{contact}. The local line \(C\) is a geometric subgroup
of the global curve by comparison of its finite torsion at the
chosen embedding. Adjoin the coefficients of
\[
 \prod_{P\in(C-\{0\})/\{\pm1\}}\bigl(X-x(P)\bigr)
\]
in a global Weierstrass equation. The stabilizer of the polynomial
is exactly the stabilizer of \(C\), globally and locally, so the
completion of this field is the local subgroup field. Adjoining
individual generators could introduce further ramification.

Transport the labels and put \(\lambda=\lambda_C,\ u=1-\lambda\).
The marked quotient is isomorphic to \(E_u\) after scaling by a
square root of a root difference. At \(\aP\) the square class of
this difference is represented by a unit in a good equation,
since changes of Weierstrass coordinates multiply differences
by squares. This extension and adjoining \(\zeta_3\) are
unramified there. Denote the resulting field by \(K\). We have
an isogeny \(\psi:E_K\to E_u\) and
\[
             v_{\aP}(4-u)=v_{\aP}(\lambda+3)=1 .
\]
This also ensures \(u\ne0,1,4\) as \(p>3\) and \(u\equiv4\).

At the selected \(\aQ\), potential multiplicative reduction is
preserved by isogeny, for instance by the infinite unipotent
inertia image. The toric line reduces modulo two to the point
labeled \(0\), since the last quotient has odd degree.
For a Legendre curve with \(j\) of negative valuation the
possibilities are exactly
\[
\begin{array}{ccc}
\toprule
\text{condition}&\text{colliding labels}&\text{surviving label}\\ \midrule
 v(\lambda)>0&0,\lambda&1\\
 v(1-\lambda)>0&1,\lambda&0\\
 v(\lambda)<0&0,1&\lambda\\ \bottomrule
\end{array}
\]
by \(j=256(1-\lambda+\lambda^2)^3/(\lambda^2(1-\lambda)^2)\).
In the last case use roots \(0,1/\lambda,1\) after local scaling.
Each integral equation is nodal with unit \(c_4\). After local
splitting the surviving point reduces to \(-1\) in the smooth
multiplicative group. It has successive halves there over the
maximal unramified extension by Hensel's lemma, since \(2\)
is invertible. They give a primitive Tate vector fixed by open
inertia, which identifies precisely the reduction of the toric
line. The middle row is forced. Hence \(v_{\aQ}(u)>0\),
proving \eqref{values}. The splitting extensions in this last
test are purely local and do not change \(K\).

\newpage
\section{Global nonvanishing and separation}
\begin{proof}[Proof of Theorem~\ref{main}]
Work first over \(K\) as constructed, with \(d=4-u\) and
\(P=[\zeta_3:\zeta_3^2:1]\). At \(\aP\) the extension
\(K(\sqrt d)/K\) is ramified quadratic and \(T_2 E_u\) is unramified.
Choose \(\sigma\in I_{\aP}\subset G_K\) changing the sign of
\(\sqrt d\). It acts by \(-I\) on \(V_2\Tw\), hence on
\(V_2 J_u\) by Lemma~\ref{isog}. A scalar proved on the rational
module acts by that scalar on the original lattice. In particular
no integral inverse to the isogeny is used. This distinction
matters here because the quotient in \cite[Lemma~5.1]{SS1}
has a kernel of even order. The dyadic cyclotomic
character is trivial on this inertia, so \(\sigma\) acts by
\(-I\) on \(M\). The exact sequence
\[
 (M_{\Qd}/M)^{G_K}\longrightarrow H^1(G_K,M)
   \longrightarrow H^1(G_K,M_{\Qd})
\]
shows that the kernel of rationalization is killed by two.
But \(2\nu(C_u)\) restricts nontrivially at \(\aQ\) by
Proposition~\ref{lower}. Thus \(\nu(C_u)_{\Qd}\ne0\) over \(K\).
The order of these operations is necessary, since after adjoining
\(\sqrt d\) the chosen sign would disappear from the absolute
Galois group of the field of definition.

Let \(\alpha:\Tw^3\to J_u\) be the dual isogeny and
\(\iota:E_u\to\Tw\) the twist isomorphism over \(K(\sqrt d)\).
Over that field form the homologically trivial cycle
\[
             z=(\alpha\circ\iota^3\circ\psi^3)^* Z_P
                      \quad\text{on } E^3 .
\]
Restriction of rational cohomology is injective. Lemma~\ref{invariants}
and the isomorphisms on \(H^1\) under the three copies of the same
elliptic isogeny give \(\xi=\Phi_E(z)\ne0\).
All these maps except \(\iota\) are defined over \(K\).
Conjugating \(\iota\) by \(\sigma\) multiplies it by inversion.
Consequently \(\sigma z=-z\), since inversion on \(J_u\) negates
\(Z_P\). In particular \(\sigma\xi=-\xi\). The action here is on
the direct limit by conjugation. The element need not belong to
the absolute Galois group over \(K(\sqrt d)\).

Repeat the construction, excluding all rational primes used earlier
and all places ramifying in the normal closures over \(F\) of the
earlier cycle fields \(K_i(\sqrt{d_i})\), as well as \(S\).
Inertia at the new place fixes every earlier conjugate. Taking
the largest index of a putative relation and applying
\(\sigma_i-1\) gives \(-2c_i\xi_i=0\) for its last coefficient
\(c_i\). The same holds for any relation modulo
\(\HH_E^{G_{F_S}}\), since \(\sigma_i\) belongs to \(G_{F_S}\).

Each orbit is finite and its span factors through a finite
Galois group. Any equivariant map \(W_i\to\sum_{j<i}W_j\)
kills \(\xi_i\) by the sign just proved, hence kills \(W_i\).
Semisimplicity over \(\Qd\) for the common finite quotient rules
out a shared simple constituent. Finally, rational dependence
modulo algebraic equivalence would yield dependence of the
images in \(\HH_E\), proving the asserted infinite rank.
\end{proof}

\casehead{Example}
For \(E:y^2+y=x^3-x^2\) one has \(c_4=16,\ \Delta=-11\),
so \(j=-4096/11\). The theorem applies to this fixed elliptic cube
over \(\overline{\Q}\). No rational ordering of its two-torsion
is required.


\clearpage
\begin{thebibliography}{99}
\small\raggedright
\bibitem{Ceresa} G. Ceresa,
\href{https://annals.math.princeton.edu/1983/117-2/p04}{\(C\) is not algebraically equivalent to \(C^-\) in its Jacobian},
\href{https://doi.org/10.2307/2007078}{\emph{Ann. of Math.} (2) \textbf{117} (1983), 285--291}.
\bibitem{Charles} F. Charles,
\href{https://www.math.ens.psl.eu/~charles/Isogenies_Duke.pdf}{Exceptional isogenies between reductions of pairs of elliptic curves},
\href{https://doi.org/10.1215/00127094-2018-0011}{\emph{Duke Math. J.} \textbf{167} (2018), 2039--2072}.
\bibitem{Conrad} B. Conrad,
\href{https://virtualmath1.stanford.edu/~conrad/248BPage/handouts/level.pdf}{Isogenies and level structures},
Stanford Math 248B course notes.
\bibitem{CEL} D. Corey, J. Ellenberg and W. Li, \href{https://arxiv.org/abs/2009.10824v2}{The Ceresa class: tropical, topological and algebraic}, \href{https://doi.org/10.1017/s1474748023000506}{J. Inst. Math. Jussieu \textbf{23} (2024), 2175--2215}. Numbering follows arXiv:2009.10824v2.
\bibitem{HM} R. Hain and M. Matsumoto, \href{https://arxiv.org/abs/math/0306037v1}{Galois actions on fundamental groups of curves and the cycle \(C-C^-\)}, \href{https://doi.org/10.1017/s1474748005000095}{J. Inst. Math. Jussieu \textbf{4} (2005), 363--403}. Numbering follows arXiv:math/0306037v1.
\bibitem{HLP} E. W. Howe, F. Lepr\'evost and B. Poonen,
\href{https://math.mit.edu/~poonen/papers/large.pdf}{Large torsion subgroups of split Jacobians of curves of genus two or three},
\href{https://doi.org/10.1515/FORM.2000.008}{\emph{Forum Math.} \textbf{12} (2000), 315--364}.
\bibitem{Jannsen} U. Jannsen,
\href{https://epub.uni-regensburg.de/26684/1/jannsen12.pdf}{Continuous \'etale cohomology},
\href{https://doi.org/10.1007/BF01456052}{\emph{Math. Ann.} \textbf{280} (1988), 207--245}.
\bibitem{MS} A. S. Merkurjev and A. A. Suslin,
$K$-cohomology of Severi--Brauer varieties and the norm residue homomorphism,
\href{https://doi.org/10.1070/IM1983v021n02ABEH001793}{\emph{Math. USSR-Izv.} \textbf{21} (1983), 307--340}.
\bibitem{Scavia} F. Scavia, \href{https://arxiv.org/abs/2307.05729v2}{Varieties over \(\overline{\Q}\) with infinite Chow groups modulo almost all primes}, \href{https://doi.org/10.1112/jlms.12994}{J. Lond. Math. Soc. (2) \textbf{110} (2024), no.~4, e12994}, arXiv:2307.05729v2 (2024).
\bibitem{Schoen} C. Schoen,
\href{https://scholars.duke.edu/publication/797305}{Complex varieties for which the Chow group mod \(n\) is not finite},
\href{https://doi.org/10.1090/S1056-3911-01-00291-0}{\emph{J. Algebraic Geom.} \textbf{11} (2002), 41--100}.
\bibitem{Schreieder} S. Schreieder, \href{https://arxiv.org/abs/2011.15047v4}{Infinite torsion in Griffiths groups}, \href{https://doi.org/10.4171/jems/1419}{J. Eur. Math. Soc. (JEMS) \textbf{27} (2025), 2571--2601}, arXiv:2011.15047v4 (2022).
\bibitem{Serre} J.-P. Serre,
Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques,
\href{https://doi.org/10.1007/BF01405086}{\emph{Invent. Math.} \textbf{15} (1972), 259--331}.
\bibitem{SGA} M. Artin, A. Grothendieck and J.-L. Verdier, eds.,
\emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas}, \href{https://doi.org/10.1007/BFb0070714}{SGA~4, vol.~3, Lecture Notes in Mathematics 305, Springer, 1973}, Exp.~XVI.
\bibitem{SS1} A. Shnidman and N. Sweeting,
\href{https://arxiv.org/abs/2612.00332v1}{Griffiths non-vanishing in families of triple products of curves},
arXiv:2612.00332v1 (2026).
\bibitem{SS2} A. Shnidman and N. Sweeting,
\href{https://arxiv.org/abs/2612.00336v1}{Nonvanishing of modified diagonal classes via semistable reduction},
arXiv:2612.00336v1 (2026).
\bibitem{AEC} J. H. Silverman,
\emph{The Arithmetic of Elliptic Curves}, 2nd ed.,
\href{https://doi.org/10.1007/978-0-387-09494-6}{Graduate Texts in Mathematics 106, Springer, 2009}.
\bibitem{Tate} J. H. Silverman,
\emph{Advanced Topics in the Arithmetic of Elliptic Curves},
\href{https://doi.org/10.1007/978-1-4612-0851-8}{Graduate Texts in Mathematics 151, Springer, 1994}.
\bibitem{Zywina} D. Zywina,
\href{https://pi.math.cornell.edu/~zywina/papers/OpenImageANTS.pdf}{Open image computations for elliptic curves over number fields}, \href{https://arxiv.org/abs/2403.16147}{arXiv:2403.16147}, Theorem~1.1.
\end{thebibliography}
\end{document}